\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.18in,height=8.92in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,enumitem,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{194867}
\definecolor{teal}{HTML}{00655F}
\definecolor{ochre}{HTML}{88471B}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Saman Farhat},pdftitle={Prescribed-order basis exchange at branch-width three},
 pdfsubject={Order completion in binary matroids}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\partnerFamily}{\mathcal F}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\tr}[1]{\ensuremath{\mathsf{#1}}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Prescribed-order basis exchange at branch-width three}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Prescribed-order basis exchange at branch-width three},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Prescribed-order basis exchange at branch-width three}{Saman Farhat}

\begin{abstract}
Two disjoint matroid bases are to trade all their elements in pairs,
keeping both sets bases after every trade. Given the order in which
one side sends its elements, can the other side choose a compatible
order? At branch-width at most two every order works. At branch-width
three the problem is NP-complete on a family of 3-connected,
nonregular binary matroids, with a width-three decomposition
supplied. The matrix is determined by the rank, and the input only
interleaves identical lists of six elements. Every partition of the
ground set of these matroids into two bases can trade places in the
same way, so the hardness comes from the prescribed order alone. For
each fixed \(0<\varepsilon<1/2\), hardness persists when every
instance with no compatible order is promised to have at least
\((1/2-\varepsilon)r\) different prefix lengths at which dropping just
that one test permits all the others to pass, where \(r\) is the rank.
The proof bounds the number of these lists that can need a rank
correction at the same time, allowing arbitrary trades between
them.
\end{abstract}
\section{The order of the trades}\label{sec:opening}

Two people each hold a spanning tree of the same graph. They want to
exchange their trees, trading one edge for one edge at every step.
Both trees must stay connected throughout. If one person has promised
to send the edges in a particular order, can the other person choose
a compatible order? For trees the answer can be no, even on four
vertices.

A finite \emph{matroid} consists of a finite ground set and a
nonempty family of subsets, the \emph{independent sets}, that is
closed under taking subsets and obeys an exchange axiom: an
independent set can be enlarged by an element of any larger
independent set. A \emph{basis} is a maximal independent set. The
\emph{rank} of a set is the size of a largest independent subset.
All bases have the same size, the rank \(r\) of the matroid. For a
connected graph, taking forests as the independent sets gives a
matroid whose bases are the spanning trees.

Let \(X,Y\) be disjoint bases. A \emph{symmetric exchange} trades one
element on each side so that both resulting sets are bases. A
\emph{reversal} takes \((X,Y)\) to \((Y,X)\) in exactly \(r\)
symmetric exchanges. Each of the \(2r\) elements must change sides,
so each moves exactly once. The \(k\)-th exchange therefore pairs
the \(k\)-th element leaving \(X\) with the \(k\)-th element leaving
\(Y\), and a reversal is specified by two orders, one of \(X\) and
one of \(Y\). We call the latter a \emph{completion} of the former.
An order of \(X\) admits a completion if some order of \(Y\)
completes it.

\subsection{A conflict on four vertices}

In the complete graph on vertices \(1,2,3,4\), write \(ij\) for the
edge with ends \(i\) and \(j\). Consider the two spanning trees
\[
       X=\{12,23,34\},\qquad Y=\{13,14,24\}.
\]
Each is a path, and no edge belongs to both. Suppose the prescribed
order is \(12,23,34\). Only \(14\) can be traded for \(12\) at the
first step. Trading for \(24\) would isolate vertex \(1\) on the
left, and trading for \(13\) would isolate vertex \(3\) on the
right. By symmetry, \(34\) also has only \(14\) as an initial
partner.

The order has no completion. Suppose it has one, and read it
backwards. The reversed sequence exchanges the trees again, from
\((Y,X)\) to \((X,Y)\), and now \(34\) is the first edge to leave
\(X\). Since \(34\) has only \(14\) as an initial partner, the first
trade of the reversed sequence brings \(14\) to \(X\). Read
forwards, \(14\) is therefore the last edge that \(Y\) gives up. But
the first trade already took it, and each edge moves exactly once.
Changing the order to \(12,34,23\) allows the partner order
\(14,13,24\), that is, the trades \(12\) for \(14\), \(34\) for
\(13\) and \(23\) for \(24\). This is the four-vertex configuration
related to the four-vertex example discussed by Gabow \cite{Gabow}. So the two
trees can be exchanged when both orders are free, while one order of
\(X\) cannot be completed.

\subsection{Results and context}

Gabow's question \cite{Gabow} allows both orders to be chosen: does
every pair of disjoint bases admit a reversal? B\'erczi,
M\'atrav\"olgyi and Schwarcz \cite[Theorem~1.2]{BMS} proved that
every pair of disjoint bases in a regular matroid does. A matroid is
\emph{representable} over a field if its elements can be labeled by
vectors whose linearly independent subsets are its independent sets.
It is \emph{regular} if it is representable over every field, and
\emph{binary} if it is representable over the two-element field
\(\F\).

A related result of Kotlar, Roda and Ziv \cite{KRZ} also fixes an
order of one basis, but demands less of the other. Its input is a
partition of one basis into ordered parts. In the case of disjoint
bases and singleton parts, it says that for any order
\(x_1,\ldots,x_r\) of \(X\) there is an order \(y_1,\ldots,y_r\) of
\(Y\) such that
\[
       (Y\setminus\{y_i\})\cup\{x_i\},\qquad
       (Y\setminus\{y_1,\ldots,y_i\})\cup\{x_1,\ldots,x_i\}
\]
are bases for every \(i\). The receiving basis \(Y\) stays a basis
at every prefix, and it also survives each individual trade made
from the initial pair. Our problem requires both current sets to be
bases at every prefix. The order \(12,23,34\) above shows the
difference. Its partners \(24,13,14\) satisfy both displayed
conditions, yet no completion exists, because the first trade must
bring \(14\).

Branch-width measures how efficiently a matroid can be split along a
tree by cuts of small connectivity. Let \(W\) be the ground set, of
rank \(r\). For a partition \(W=S\cup T\), the \emph{connectivity}
of the cut is \(\lambda(S)=\rk S+\rk T-r\). It is zero exactly when
the matroid is a direct sum across the cut. A \emph{branch
decomposition} is a tree whose leaves are the elements of \(W\).
Deleting an edge partitions the leaves into \(S,T\), and the width
of that edge is \(\lambda(S)+1\). The \emph{branch-width} is the
least width that some tree attains on all its edges. We use cut
width equal to connectivity plus one, with the precise definition in
Section~\ref{sec:width}. A matroid on at least four elements is
\emph{3-connected} if \(\lambda(S)\ge\min\{2,|S|,|T|\}\) for every
partition. Thus a side with one element has connectivity one, and
every other cut has connectivity at least two. Our results locate a
threshold for the prescribed-order problem.

We study a family \(M_m\) of binary matroids, one for each integer
\(m\ge1\). Each has rank \(6m\) and two distinguished bases \(X,Y\),
each divided into \(m\) blocks of six elements. The same
six-by-six binary matrix is used for every block, with a single
rank-one update connecting all the blocks. Section~\ref{sec:family}
gives the entries. A word in which each letter \(1,\ldots,m\) occurs
six times orders \(X\) as follows. Read it letter by letter, and at
each occurrence of a letter take the next unused element of the
corresponding block. Its elements are read in a fixed order, called
their natural order.

\begin{theorem}\label{th:main}
Given such a word, deciding whether its order of \(X\) admits a
completion in \(M_m\) is NP-complete. The matroids \(M_m\) are
3-connected, nonregular and of branch-width exactly three.
The result holds with a width-three decomposition supplied.
It holds both for unrestricted partners and for the variant requiring
each trade to take place within one block.
\end{theorem}

The word carries the entire instance in Theorem~\ref{th:main}. Once
its length is known, the representation and the two bases are fixed.
In fact, every order of \(X\) passes any four intermediate tests if
those are the only tests imposed. Here a test asks that both current
sets be bases after \(k\) trades, for one value of \(k\) strictly
between \(0\) and \(6m\). Five tests can already rule out a
completion (Proposition~\ref{prop:short}).

Below width three the order causes no difficulty at all.

\begin{theorem}\label{th:two}
Let \(X,Y\) be disjoint bases of any finite matroid of branch-width
at most two. There is a bijection \(f:X\to Y\) such that exchanging
any subset of \(X\) with its image preserves both bases.
In particular every prescribed order has a completion.
\end{theorem}

Thus at width two a single bijection serves every order, which is
more than a reversal. Prescribing one element of an order is less
than prescribing the whole order. Mira's manuscript \cite{Mira}
states that at branch-width at most three one can choose both orders
while requiring any one specified element to move last. This
includes existence of a reversal on our family. We give a separate
result about the minimum number of exchanges across its block
partition. It prescribes no order.

\begin{theorem}\label{th:free}
For every \(m\ge1\), any partition of the ground set of \(M_m\) into
two bases admits a reversal. If each block has six elements on each
side, the reversal can use only exchanges within blocks. In every
other case the minimum number of exchanges between different blocks
is two.
\end{theorem}

For the distinguished pair a reversal follows immediately from a
six-element calculation in Section~\ref{sec:family}. For arbitrary
partitions we prove Theorem~\ref{th:free} in Section~\ref{sec:free}
using a finite verification on a single block. The hardness proof is
independent of that verification.

\subsection{The two tests at a prefix}\label{sec:tests}

Write \([r]=\{1,\ldots,r\}\). Suppose a matroid with disjoint bases
\(X,Y\) is represented over a field. The columns labeled by \(X\) are
linearly independent, so they form a basis of the column space. We
can discard the other elements and take this basis as coordinates.
The representation becomes \([I_r\mid P]\), where \(P\) is
invertible because \(Y\) is a basis too. The elements of \(X\) label
the rows of \(P\) and those of \(Y\) its columns.

At a prefix of length \(k\), let \(A\subseteq X\) and \(J\subseteq Y\)
be the sets that have left their original sides. The current sets are
\[
                 (X\setminus A)\cup J,\qquad (Y\setminus J)\cup A .
\]
Each has \(r\) columns, so it is a basis exactly when it is linearly
independent. Expanding each determinant along the identity columns
gives the family of \emph{feasible partner sets}
\begin{equation}\label{eq:two}
 \partnerFamily_P(A)=\{J\subseteq Y: |J|=|A|,\
          \det P[A,J]\ne0,\ \det P[A^c,J^c]\ne0\}.
\end{equation}
Here \(A^c=X\setminus A\) and \(J^c=Y\setminus J\). The determinant of
the empty matrix is one. We call the two minors in \eqref{eq:two}
the \emph{selected} and \emph{complementary} minors. Thus \(J\) can
be the set of partners that have arrived when \(A\) has left
precisely when \(J\in\partnerFamily_P(A)\).

A \emph{checkpoint} is a prefix length. Fix an order of \(X\) and
let \(A_k\) be its first \(k\) elements. The order \emph{passes}
a set \(K\) of checkpoints if we can choose nested \(J_k\in\partnerFamily_P(A_k)\)
for \(k\in K\), meaning that \(J_k\subseteq J_l\) whenever \(k<l\).
Nested sets come from a single partner order that works at the
tested times. List the successive differences in any order within
each difference, and put the elements outside the largest \(J_k\)
after the last tested prefix. The untested times are unconstrained.
A feasible set at step \(k\) is \emph{reachable} if it occurs in a
chain passing every step through \(k\). That is, it is the last of
nested sets \(J_i\in\partnerFamily_P(A_i)\) for \(1\le i\le k\). The
order admits a completion exactly when \(Y\) is reachable, since
\(\partnerFamily_P(X)=\{Y\}\).

The next theorem shows that words without a completion can require
extensive testing even within the family of Theorem~\ref{th:main}.

\begin{theorem}\label{th:many}
For every fixed \(0<\varepsilon<1/2\), it is NP-hard to distinguish
words that admit a completion from words that admit none but have
the following property. For at least \((1/2-\varepsilon)r\) distinct
integers \(k\) with \(1\le k<r\), there is a partner order that
passes every prefix length except \(k\).
\end{theorem}

The partner order may depend on \(k\). For such a word every set of
fewer than \((1/2-\varepsilon)r\) tests passes, because it omits at
least one of these lengths \(k\). So no smaller set of
checkpoints can show that the word has no completion. The statement
concerns certificates consisting of prefix lengths. It gives no lower
bound on the size of other kinds of certificates.

The hardness proof rests on the two tests in \eqref{eq:two}. Take a
single block of \(M_m\) on its own, without the update that connects
it to the other blocks. The natural order of its six elements of
\(X\) has feasible sets that cannot be nested through all five
proper prefixes. The reduction prescribes this order in every block,
so a global completion must compensate for a defect in each block.
Lemma~\ref{lem:gap} in the next section identifies, for every such
block, a whole interval of times during which the compensation must
be going on. It also bounds the number of these intervals that can
overlap at one time. That bound comes from the rank of the update.

\section{A bound on overlapping gaps}\label{sec:gaps}

The hardness proof in Section~\ref{sec:reduction} compares its matroid
with a simpler one that treats the blocks of the construction
independently. Here we bound how much the two matroids can differ at
any one time, and we turn the bound into a restriction on gaps.

Let \(M\) be a matroid on the disjoint union of bases \(X,Y\) of
size \(r\). Partition the ground set into blocks \(B_i=X_i\cup Y_i\),
where \(X_i\subseteq X\), \(Y_i\subseteq Y\) and
\(|X_i|=|Y_i|=d_i\). On each block choose a comparison matroid
\(N_i\) in which \(X_i,Y_i\) are bases. Write \(N=\bigoplus_iN_i\)
for their direct sum. This means that independence is tested
separately in each block, so ranks add. Put
\[
        t=\max_{Z\text{ a basis of }M}\bigl(r-\rk_N Z\bigr).
\]
Thus an actual basis of \(M\) can be short of full rank by at most
\(t\) in the comparison matroid.

This number also equals \(\max_S(\rk_M S-\rk_N S)\), where \(S\)
ranges over all subsets of the ground set. Indeed, extend a largest
\(M\)-independent subset of \(S\) to an \(M\)-basis \(Z\). The
\(r-\rk_M S\) added elements raise the \(N\)-rank by at most their
number, so \(\rk_N Z\le \rk_N S+r-\rk_M S\), giving one inequality.
Taking \(S=Z\) for a basis \(Z\) that attains the maximum gives the
other.

In the matrix setting, if \(M,N\) are represented over the same field
by \([I\mid P]\) and \([I\mid Q]\) in the same labeling, it follows
that
\begin{equation}\label{eq:loss}
  t=\max_{A\subseteq X,\,J\subseteq Y}
     \bigl(\rk P[A,J]-\rk Q[A,J]\bigr)\le \rk(P-Q).
\end{equation}
Here \(P[A,J]\) is the submatrix of \(P\) with rows \(A\) and
columns \(J\). In fact, writing \(S=(X\setminus A)\cup J\),
elimination of the identity columns gives
\(\rk_M S=r-|A|+\rk P[A,J]\) and the corresponding formula for
\(N\). The last inequality holds because \(P[A,J]-Q[A,J]\) is a
submatrix of \(P-Q\). These submatrices may be rectangular.

From here on, fix an order of \(X\). We call a prefix length a
\emph{time}, so time \(k\) is the moment after the first \(k\)
trades. The order \emph{passes} a set \(K\) of times in \(M\) if
some partner order makes both current sets bases of \(M\) at every
time in \(K\). For represented matroids this agrees with
Section~\ref{sec:tests}, and nothing is required at times outside
\(K\). In the prescribed order of \(X\), write \(s_{i,1}<\cdots<s_{i,d_i}\)
for the positions occupied by \(X_i\). Its \(j\)-th \emph{gap} is
\[
       G_{i,j}=\{k:s_{i,j}\le k<s_{i,j+1}\},\qquad 1\le j<d_i .
\]
At each of these times exactly \(j\) elements of \(X_i\) have moved.
The number of elements of \(Y_i\) that have moved can change during
the gap. Call block \(i\) \emph{obstructed} if the induced order of
\(X_i\) has no completion in \(N_i\). In such a completion the
current sets are \((X_i\setminus A)\cup J\) and
\((Y_i\setminus J)\cup A\), where \(A\subseteq X_i\) and
\(J\subseteq Y_i\) are the moved elements.

The next lemma localizes the difference to a single gap of each
obstructed block. It also bounds how many of these gaps can overlap
at a tested time.

\begin{lemma}\label{lem:gap}
If the prescribed order passes \(K\) in \(M\), one can choose one gap
of each obstructed block so that every \(k\in K\) belongs to at most
\(2t\) chosen gaps.
\end{lemma}
\begin{proof}
Fix a witnessing partner order. At time \(k\in K\) write \(Z,Z'\)
for the two current bases, with \(Z\) the set containing the
remaining elements of \(X\). The contribution of block \(i\) to the
total rank deficit is
\[
       \delta_i(k)=d_i-\rk_{N_i}(Z\cap B_i)
                     +d_i-\rk_{N_i}(Z'\cap B_i).
\]
These are nonnegative integers and \(\sum_i\delta_i(k)\le2t\). We
call \(\delta_i(k)\) the deficit of block \(i\).

A zero deficit forces the local sets to be bases. If
\(\delta_i(k)=0\), both local sets span. Since together they contain
\(2d_i\) elements, and a spanning set has at least \(d_i\), each
must be a basis. In gap \(j\) this forces exactly \(j\) elements of
\(Y_i\) to have moved: \(Z'\cap B_i\) contains the \(j\) moved
elements of \(X_i\) and has \(d_i\) elements in all.

Suppose that for some obstructed block \(i\) every gap contains a
tested time with zero deficit. Take one such time \(k_j\) from each
gap \(j\). These times increase with \(j\). By the previous
paragraph the moved subsets of \(Y_i\) at them are nested and their
sizes are \(1,\ldots,d_i-1\). Appending the empty and full sets
gives a complete local partner order, a contradiction to the
obstruction. Choose a gap without any such time in each obstructed
block. At any tested time every chosen gap containing it contributes
at least one to the total deficit, so their number is at most \(2t\).
\end{proof}

A gap containing no tested time may be chosen without any cost. When
every prefix is tested, a chosen gap has positive deficit throughout.
The proof allows the two elements exchanged in a trade to belong to
different blocks. This freedom matters in the necessity argument for
the reduction.

\section{A six-row obstruction and its repairs}\label{sec:family}

All matrices from now on are over \(\F\). We define the family
\(M_m\) of Theorem~\ref{th:main}, which consists of copies of one
\(6\times6\) block coupled by a single rank-one update. We then
study one block on its own. The natural order of its rows has no
completion in the comparison matroid, where the coupling is absent,
but five partner orders each repair exactly one of its failing
tests.

Write \(e_j\) for the \(j\)-th coordinate vector. We use
\[
 D=\begin{pmatrix}
 0&0&1&1&1&0\\
 1&0&1&0&1&1\\
 0&1&0&1&1&1\\
 0&1&0&0&1&1\\
 1&0&0&0&1&1\\
 0&0&1&1&0&1
 \end{pmatrix},\qquad
 u=\begin{pmatrix}1\\1\\0\\0\\0\\1\end{pmatrix},\qquad
 v=e_1,\qquad E=D+uv\trans .
\]
Let \(D_0\) be block diagonal with \(m\) copies of \(D\). Stack \(m\)
copies of \(u\) to form \(U\), and similarly form \(V\) from \(v\).
Define
\begin{equation}\label{eq:matrix}
       P_m=D_0+UV\trans,\qquad
       M_m\text{ represented by }[I_{6m}\mid P_m].
\end{equation}
The two sets of \(6m\) columns are \(X,Y\). Block \(i\) consists of
the corresponding six columns on each side, called \(X_i,Y_i\).
Elimination gives \(\det D=1\). The update \(UV\trans\) is nonzero
only in the first column of each block, where it equals \(U\).
Since \(u=De_3\), forming \(P_m\) adds the sum of the third columns
of all blocks to the first column of each block. The third columns
stay fixed. Subtracting them again recovers \(D_0\), so \(P_m\) is
invertible, as is \(P_1=E\). Thus \(X,Y\) are bases. Our comparison
matroid on each block is represented by \([I_6\mid D]\). In
particular the comparison block and \(M_1\) are different.

\subsection{Where the natural order fails}

The \emph{natural order} of a block lists its rows as
\(1,2,3,4,5,6\). Represent \(J\subseteq[6]\) by the integer
\(\sum_{j\in J}2^{j-1}\), called its \emph{mask}. For example \(17\)
denotes \(\{1,5\}\). For \(D\), the two tests
in \eqref{eq:two} give the following table for the row order
\(1,2,3,4,5,6\). The step is the number of rows that have moved.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Step & Feasible masks & Reachable masks\\
\midrule
1 & 16 & 16\\
2 & 5, 17, 48 & 17, 48\\
3 & 13, 14, 21, 26, 28, 37, 38, 41, 42, 52, 56 & 21, 52, 56\\
4 & 15, 27, 58 & 58\\
5 & 31 & none\\
\bottomrule
\end{tabular}
\end{center}
To obtain the last column start from the empty set and at each step
retain the feasible masks containing a previously reachable mask.
For instance, mask \(5\) represents \(\{1,3\}\) and omits the required column
\(5\) from step one. At step four only the set \(\{2,4,5,6\}\) of mask \(58\) is
reachable. The sole feasible set at step five excludes column \(6\).
Thus the natural order is obstructed.

By \eqref{eq:loss}, \(t\le1\) for \(P_m\) compared to \(D_0\).
Consequently Lemma~\ref{lem:gap} permits at most two chosen gaps at
any tested time. We next show how to attain that bound when the two
defects affect different minors.

\subsection{Five partner orders}

In the table below the rows move in natural order. Each listed order
passes every step for \(E\). For \(D\) exactly one of the two minors
vanishes at exactly one step. We call this a \emph{repair} of the
indicated kind in that gap. The step is the first time of the gap,
and the repair is \emph{active} from then until the next row of the
block moves.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
Gap & Vanishing minor in \(D\) & Partner order\\
\midrule
1 & Selected      & \(1,3,4,2,5,6\)\\
1 & Complementary & \(3,1,4,2,5,6\)\\
3 & Selected      & \(5,1,4,2,3,6\)\\
5 & Selected      & \(5,6,4,2,1,3\)\\
5 & Complementary & \(5,6,4,2,3,1\)\\
\bottomrule
\end{tabular}
\end{center}
Both tables can be verified by binary elimination. In the first repair,
for instance, the leading entry \(D_{11}=0\) becomes \(E_{11}=1\).
The other test at this step and both tests at every later step pass
in both matrices.

The repairs are meant to be used in many blocks at once. To decide
when this is possible, we need the effect of a rank-one update on a
determinant.

\begin{lemma}\label{lem:det}
For square diagonal blocks \(C_i\) and conformally partitioned column
vectors \(p,q\), let
\(a_i=\det C_i\) and \(b_i=\det(C_i+p_iq_i\trans)-a_i\). Then
\begin{equation}\label{eq:update}
 \det\bigl(\operatorname{diag}(C_i)+pq\trans\bigr)
    =\prod_i a_i+\sum_i b_i\prod_{j\ne i}a_j .
\end{equation}
\end{lemma}
\begin{proof}
Expand by multilinearity in the columns. Choosing no column from the
update gives \(\prod_i a_i\). Choosing two or more columns
from the update gives proportional columns. If just one update column
is chosen, say in block \(i\), only the entries of \(p_i\) can
contribute, since the other blocks must use all their own rows.
Summing over the columns in that block gives \(b_i\prod_{j\ne i}a_j\):
the factor \(\prod_{j\ne i}a_j\) comes from the other blocks, and what
remains is the part of \(\det(C_i+p_iq_i\trans)\) with exactly one
updated column, which is \(b_i\).
\end{proof}

Suppose now that every row is paired within its own block according
to one line of the repair table, and moves together with its partner.
Then at any time each block has as many rows moved as columns. For
either test, the relevant minor of \(D_0\) has square diagonal blocks.
Its update is the restriction of \(UV\trans\) to the corresponding
rows and columns. This is the situation of Lemma~\ref{lem:det}. A
local test that passes in \(D\) has \((a_i,b_i)=(1,0)\), since it also
passes in \(E\). The failed test has \((a_i,b_i)=(0,1)\).
Formula~\eqref{eq:update}
gives determinant one if at most one local test of this kind fails,
and zero if two fail in the same minor. Thus one selected and one
complementary repair can be active together, since they fail in
different minors, but two repairs of the same kind cannot.

In particular, processing the blocks consecutively with the first line
of the table gives a reversal of the distinguished pair for every \(m\).
The difficulty in Theorem~\ref{th:main} comes from interleaving the
blocks.

\subsection{What can four checkpoints detect?}

An intermediate checkpoint is a time \(k\) with \(1\le k<6m\). No set
of at most four intermediate checkpoints can detect a missing
completion on the family \(M_m\), whereas five can for \(m=11\).

\begin{proposition}\label{prop:short}
Every row order of \(P_m\) passes every set of at most four intermediate
checkpoints. For \(m=11\) some row order fails a set of five.
\end{proposition}
\begin{proof}
We first solve the problem on a single block. Put
\(H(A)=\partnerFamily_D(A)\cap\partnerFamily_E(A)\), the sets of
columns that pass both tests in both matrices. For each of the
\(6!\) row orders, omit one of the five proper nonempty prefixes.
Start with \(\mathcal R=\{\varnothing\}\). For each retained prefix
\(A\), in increasing order, replace
\[
    \mathcal R\ \longleftarrow\
       \{J\in H(A): L\subseteq J\text{ for some }L\in\mathcal R\}.
\]
Thus \(\mathcal R\) is always the family of partner sets reachable
through the retained prefixes. All \(720\cdot5=3{,}600\) final
families are nonempty. Their members are proper subsets of the six
columns, and the full set extends each of them. So every row order
passes any four of the five tests. This finite calculation is
reproduced by \texttt{binary.py}. A shorter list follows by dropping
further tests.

At four global checkpoints each block sees at most four distinct
proper nonempty prefixes, which are the sets of its rows that have
moved. Use the nested local choices just found, repeating a set
when the local prefix does not change. Empty and full prefixes have
their forced choices, namely the empty and the full set of columns.
Taking unions gives nested global partners. In both tests all local
pairs are \((a_i,b_i)=(1,0)\), so
\eqref{eq:update} proves feasibility.

For the converse, process eleven blocks in six rounds, taking row \(j\)
from every block in round \(j\). Test the ends of the first five rounds.
Every block is obstructed and every gap contains one tested time.
Lemma~\ref{lem:gap} chooses one gap per block, and each of the five
tested times lies in at most two of them. Eleven chosen gaps cannot
fit into five times of capacity two.
\end{proof}

\section{Encoding a formula in one order}\label{sec:reduction}

We prove the complexity assertion of Theorem~\ref{th:main}. The
problem lies in NP: a proposed permutation of the \(6m\) columns is
a certificate, and we can build \(P_m\) and check all its prefix
pairs by elimination in polynomial time. For hardness we reduce from
satisfiability of Boolean formulas in conjunctive normal form with
three distinct variables per clause. D\"ocker \cite[Theorem~1]{Docker}
shows that the problem stays NP-complete when no clause repeats, the
literals of a clause all have one sign, and each variable occurs
exactly twice with each sign. Our construction uses none of these
restrictions.

The idea is to give every block the natural local row order, so that
every block is obstructed in the comparison matroid. A completion then
has to compensate for a defect in each block. The construction
associates a block with each variable, each literal region and each
clause, and it adds sixteen blocks to every separator. The gap chosen
by a variable block will be one of its two regions and thus encode a
truth value. The gap chosen by a clause block will be the slot of one
of its occurrences. The separator blocks fill the separators and leave
room for nothing else.

The reduction uses two facts about the same row order. Every
completion, including one that trades across blocks, gives intervals
of overlap at most two by Lemma~\ref{lem:gap}. Conversely, for a
satisfiable formula we can choose intervals with at most one repair
of each kind at any time. The repair table then supplies an explicit
completion. We need no converse for arbitrary choices of intervals.

\subsection{Slots and the blocks assigned to them}

Let the variables be \(x_1,\ldots,x_n\) and let there be \(h\) clauses.
A \emph{slot} is a designated time at which the two sets will be tested.
Arrange the literal regions in the order
\[
              x_1,\ \neg x_1,\ x_2,\ \neg x_2,\ \ldots,\ x_n,\ \neg x_n .
\]
Within a region give each occurrence of its literal a distinct slot,
in clause order. Give an unused literal one dummy slot, so that its
region is nonempty. Insert a \emph{separator} of eight consecutive
slots immediately after every region, including the last one.

Number the slots from zero. A block is specified by six increasing
integer boundaries \(p_1<\cdots<p_6\), and its five gaps are the
successive nonempty intervals of integer slots \([p_j,p_{j+1})\).
Local row \(j\) moves at boundary \(p_j\), before the slot of that
number. There are four kinds of block. Figure~1 shows the gaps of a
variable block and a clause block. For each we mark some gaps as
\emph{candidates} for a completion. The necessity argument
may use all five gaps.

\paragraph{Separator blocks.}
Number the slots of one separator locally from \(1\) to \(8\).
For each \(s\) add two blocks. If \(s\le4\), their five intervals
are the singleton slots \(s,s+1,\ldots,s+4\), with gap 1 marked.
If \(s\ge5\), use the singleton slots \(s-4,\ldots,s\), with gap 5
marked. The marked interval of each block is thus slot \(s\).
For the pair mark one repair of each kind.

All five gaps of these sixteen blocks lie in the separator. By
Lemma~\ref{lem:gap} with \(t\le1\), a tested time lies in at most
two chosen gaps, so the eight slots have capacity exactly sixteen.
In any valid gap choice the sixteen blocks must fill every slot,
leaving no room for any other block. Conversely the marked choices
fill every slot with one repair of each kind.

\paragraph{Region blocks.}
Add one block for each literal region. Its first interval is the whole
region. Its next four intervals are the first four singleton slots
of the following separator. Mark the first gap for a complementary
repair. The separator forces this gap, leaving one unit of capacity
at every slot in the region.

\paragraph{Variable blocks.}
Add one block per variable. Its first three gaps are the positive
region, the intervening separator and the negative region. Gaps 4 and
5 are the first two singleton slots of the next separator. Mark gaps
1 and 3 for selected repairs. The chosen region will represent the
literal made false by the assignment.

\paragraph{Clause blocks.}
For a clause, let \(a<b<c\) be its occurrence slots in time order.
The six boundaries of its block are
\[
                     a,\ a+1,\ b,\ b+1,\ c,\ c+1 .
\]
Gaps 1, 3 and 5 consist of one occurrence each. Mark them for selected
repairs. Gaps 2 and 4 each contain an entire separator, since consecutive
occurrences in the clause belong to different variables. In particular
all six boundaries are distinct.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    chosen/.style={draw=teal,fill=teal!9,thick},
    blocked/.style={draw=black!50,fill=black!5},
    lab/.style={font=\footnotesize}]
\node[anchor=west,inner sep=0pt,font=\small\bfseries] at (0,1.38) {Variable block};
\draw[chosen] (0,0) rectangle (3.4,.62);
\draw[blocked] (3.4,0) rectangle (6.6,.62);
\draw[chosen] (6.6,0) rectangle (10,.62);
\draw[blocked] (10,0) rectangle (13.2,.62);
\foreach \i in {1,...,7} {
 \draw[black!30] (3.4+.4*\i,0)--++(0,.62);
 \draw[black!30] (10+.4*\i,0)--++(0,.62);}
\foreach \i in {1,...,8}{
 \node[lab] at (3.2+.4*\i,.31) {\i};
 \node[lab] at (9.8+.4*\i,.31) {\i};}
\node at (1.7,.31) {region of \(x_i\)};
\node at (8.3,.31) {region of \(\neg x_i\)};
\node[lab] at (5,.94) {separator};
\node[lab] at (11.6,.94) {separator};
\foreach \x/\t in {1.7/1,8.3/3}{\node[lab,text=teal] at (\x,-.32) {gap \t};}
\node[lab] at (5,-.32) {gap 2};
\foreach \x in {0,3.4,6.6,10,10.4,10.8}{\fill[ink] (\x,0) circle(1.6pt);}
\draw[thin] (10.2,-.07) -- (10.2,-.34) -- (10.6,-.34) -- (10.6,-.07);
\node[lab,anchor=west] at (10.78,-.34) {gaps 4 and 5};
\begin{scope}[yshift=-2.65cm]
\node[anchor=west,inner sep=0pt,font=\small\bfseries] at (0,1.13) {Clause block};
\draw[blocked] (1.1,0) rectangle (6.05,.62);
\draw[blocked] (7.15,0) rectangle (12.1,.62);
\foreach \x/\c/\j in {0/a/1,6.05/b/3,12.1/c/5}{
  \draw[chosen] (\x,0) rectangle ++(1.1,.62);
  \node at (\x+.55,.31) {\(\c\)};
  \node[lab,text=teal] at (\x+.55,-.32) {gap \j};
  \fill[ink] (\x,0) circle(1.6pt);
  \fill[ink] (\x+1.1,0) circle(1.6pt);}
\node[lab] at (3.575,.31) {contains a separator};
\node[lab] at (9.625,.31) {contains a separator};
\node[lab] at (3.575,-.32) {gap 2};
\node[lab] at (9.625,-.32) {gap 4};
\end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.95\linewidth}\small
\textbf{Figure 1.} The dots mark the six row events of each block.
The outlined regions and the three single slots \(a,b,c\) are candidates.
The two rows show separate portions of the time line at different scales.
\end{minipage}
\end{minipage}
\end{center}

\subsection{From slots to a single permutation}\label{sec:batches}

Several blocks can have an event at the same boundary. Here an
\emph{event} is the move of a local row at its boundary, and the
events at one boundary form a \emph{batch}. Their order is part of the
instance, so it must be fixed before a truth assignment is
chosen. A local row \(j\) ends gap \(j-1\) if \(j>1\) and starts gap
\(j\) if \(j<6\). In each block no two marked gaps are adjacent.
Hence no event can both end and start a marked gap.

At boundary \(t\), perform all events ending a marked gap first, then
the events incident with no marked gap, then all events starting one.
Among the ending events put the clause event first if present.
Among the starting events put the clause event last if present.
There is at most one of each, since each occurrence has its own slot.
Break remaining ties by block index in order of construction.
Thus repairs that end at a boundary are removed before repairs that
start there are added. This convention will be useful in
Section~\ref{sec:many}.
Process boundaries in increasing order, including the boundary after
the last slot. The result is a word with each letter appearing six
times. Its construction uses only the formula.

More precisely, the checkpoint of slot \(t\) is the number \(k(t)\)
of row events at boundaries at most \(t\). It is the time just after
the batch at \(t\). Thus local row \(j\)
has moved by that checkpoint precisely when \(p_j\le t\).
Consequently \(k(t)\in G_{i,j}\) for block \(i\) exactly when
\(p_j\le t<p_{j+1}\) in that block, so a gap made of slots is also a
gap in the sense of Section~\ref{sec:gaps}. If a batch is empty, two slots
may refer to the same checkpoint. The capacity inequality holds at
each of them, and the intervals still have the specified membership.

\subsection{Correctness}

\paragraph{From a completion to an assignment.}
Each block has the natural local row order, so every block is
obstructed. Suppose the word has a completion. Apply
Lemma~\ref{lem:gap} to all the slot checkpoints. It gives
one interval per block, with at most two intervals at any slot.
The separator blocks exhaust their
separators. This forces every region block to choose its first gap
and every variable block to choose either its first or its third.
Set \(x_i\) false if its block chooses the positive region and true
if it chooses the negative region. Every false literal now has all
its slots filled by its region and variable blocks.

A clause block cannot choose either gap containing a separator.
It must choose a singleton occurrence, and that occurrence cannot
belong to a false literal, whose slots are full. Hence every clause has
a true literal.
This argument does not assume that a partner comes from the same
block as its row.

\paragraph{From an assignment to a completion.}
Let the formula have a satisfying assignment. Use the marked repairs
for the separators and the region blocks.
In each variable block choose the false region. For each clause choose
one true occurrence. Every chosen gap was marked before the assignment
was known. Use the corresponding line of the repair table in each
block, pairing each row with the indicated column of its own block.

Consider first the checkpoints of the slots.
Each separator slot has one repair of each kind. Each literal slot
has one complementary repair from its region block. In a false region
the variable uses the selected repair. In a true region at most one
clause can use that repair at a given slot, since occurrences have
distinct slots. Thus both tests pass at slot checkpoints.

Consider next the individual exchanges inside any batch. A chosen repair
can cease only in the first part of the batch and can start only in
the last part. The active repairs in the first part are a subset of
those present before the batch. In the last part they are a subset
of those present after it. The middle part leaves them unchanged.
Before the first batch and after the last there are no active repairs.
Between batches nothing changes. Hence no step has two repairs of the
same kind. Lemma~\ref{lem:det} proves that every exchange is legal.

There are \(32n\) separator blocks, \(2n\) region blocks, \(n\)
variable blocks and \(h\) clause blocks, so \(m=35n+h\).
The number of slots is at most \(3h+18n\). Sorting the events and
writing the word take polynomial time. This proves the claimed
NP-completeness for either choice of the partner restriction.\hfill\(\square\)

\paragraph{An explicit pair of instances.}
Take all eight clauses obtained by choosing a sign for each of the
three variables \(x_1,x_2,x_3\). Each assignment falsifies exactly
one clause. The resulting word at rank \(6(105+8)=678\) has no
completion. Deleting any one clause leaves a satisfying assignment
and gives a word with a completion at rank \(672\).

\section{Connectivity of the binary family}\label{sec:connectivity}

We now prove the two structural properties of \(M_m\) stated in
Theorem~\ref{th:main}. For a partition \(S,T\) of the ground set of a
matroid of rank \(r\), put
\(\lambda(S)=\rk S+\rk T-r\).
This is the connectivity of a cut. Always
\(\lambda(S)\le\min\{|S|,|T|\}\), because \(\rk T\le\rk(S\cup T)\) and
\(\rk S\le|S|\). A matroid on at least four elements is \emph{3-connected} if
\(\lambda(S)\ge\min\{2,|S|,|T|\}\) for every partition. A side with one
element is required to have connectivity one. For partitions with at
least two elements on each side the requirement is \(\lambda(S)\ge2\).

\begin{proposition}\label{prop:conn}
For every \(m\ge1\), \(M_m\) is 3-connected and nonregular.
\end{proposition}
\begin{proof}
Each element belongs to a basis and is omitted by another, so a
singleton side has connectivity one. For any cut write
\(X_S=X\cap S\), and similarly for \(X_T,Y_S,Y_T\). Eliminating
identity columns gives
\begin{equation}\label{eq:cut}
      \lambda(S)=\rk P_m[X_S,Y_T]+\rk P_m[X_T,Y_S].
\end{equation}
Suppose both sides have at least two elements and the sum is at most
one. Interchange the sides if necessary so that \(P_m[X_T,Y_S]=0\).

\paragraph{The local cut.}
First take \(m=1\), so the matrix is \(E\).
If all rows lie in \(S\), the first term in \eqref{eq:cut} is
\(|Y_T|=|T|\), since the columns are independent. If at most one row
lies in \(S\), then \(Y_S\) is empty since every column has at least
two nonzero entries: a column of \(Y_S\) would be nonzero on the rows
of \(X_T\). Then \(S\) has at most one element, contrary to
assumption. Thus we need only consider at least two rows in
\(S\) and at least one in \(T\).

Every column meeting a row of \(T\) belongs to \(Y_T\), since a column
of \(Y_S\) is zero on the rows of \(X_T\). If row 1 is
in \(T\), use columns \(1,3,4,5\), its support in \(E\). The other
five rows restricted to those columns are
\[
                    0101,\quad 0011,\quad 0001,\quad 1001,\quad 1110.
\]
They are distinct and nonzero. If row 6 is in \(T\), its support
is \(1,3,4,6\) and the other five restrictions are
\[
                    1110,\quad 0101,\quad 0011,\quad 0001,\quad 1001.
\]
In either case two rows in \(S\) give rank at least two over \(\F\),
since distinct nonzero vectors are independent over \(\F\). If
rows 1 and 6 both lie in \(S\), every possible row in \(T\)
meets both columns 5 and 6. On these two columns rows 1 and 6 form
the identity matrix, so the first term is at least two again. Every
case contradicts the bound of one.

\paragraph{Passing to all blocks.}
Each diagonal block of \(P_m\) is \(E\). Restricting both submatrices
in \eqref{eq:cut} to one block cannot increase their ranks. By the
local argument, every block has at least eleven of its twelve elements
on one side. If that side is \(S\), all its rows are in \(S\).
Indeed a lone row in \(T\) would be zero on all six local columns,
which lie in \(Y_S\), but no row of \(E\) is zero. Similarly a block
mostly in \(T\) has all its columns in \(T\).

If all blocks are mostly in \(S\), then \(X_T\) is empty, and
independence of the columns gives \(\lambda(S)=|T|\). If all are
mostly in \(T\), then \(Y_S\) is empty, and independence of the
rows gives \(\lambda(S)=|S|\). Otherwise choose a block \(i\) mostly
in \(S\) and a block \(j\) mostly in \(T\). Among the rows of \(j\)
in \(T\), at least one lies in the support of \(u\), which has size
three. It meets column 1 of block \(i\), since every first column
contains \(u\). Hence that column is in \(T\).
Column 1 of block \(j\) is also in \(T\). On the six rows of block
\(i\) these columns are \(Ee_1\) and \(u\), distinct nonzero vectors.
This contradicts \eqref{eq:cut}.

\paragraph{Nonregularity.}
Contract all identity columns except the first three in one block.
In a representation this takes the quotient by the span of the
contracted columns, here just retaining the three indicated rows.
Keep the three unit columns and local columns 3 through 6 of \(P_m\),
deleting the rest. The four extra vectors are
\(110,101,111,011\). With the three unit columns these are the seven
nonzero vectors of \(\F^3\). They represent the Fano matroid.

For completeness, suppose this matroid had a real representation.
Normalize the three unit columns and rescale the representatives
of \(110,101,011\) to \(p=(1,a,0)\), \(q=(1,0,b)\),
\(z=(0,1,c)\), with \(abc\ne0\).
The point \(111\) lies in each of the spans of
\(\{p,e_3\},\{q,e_2\},\{z,e_1\}\). After rescaling it must be
\((1,a,b)\) and \(ac=b\). Yet \(p,q,z\) are dependent in the Fano
matroid and have real determinant \(-b-ac=-2b\ne0\).
Deletion and contraction preserve representability over a given
field, so \(M_m\) cannot be regular.
\end{proof}

\section{The branch-width threshold}\label{sec:width}

A \emph{branch decomposition} is a tree whose leaves are the elements
of the ground set and whose internal vertices have degree three.
Deleting an edge partitions the leaves into sets \(S,T\). The width
of this edge is \(\lambda(S)+1\), with \(\lambda\) as in
Section~\ref{sec:connectivity}. The \emph{branch-width} is the
minimum, over all such trees, of the largest edge width.
We use the convention of Hall, Oxley, Semple and Whittle \cite{HOSW}.
Only ground sets of size at least two need a tree below.

\subsection{A tree for the hard instances}

\begin{proposition}\label{prop:width}
The branch-width of \(M_m\) is exactly three. A decomposition of this
width can be constructed from \(m\) in linear time.
\end{proposition}
\begin{proof}
We first decompose a single block. Label the elements of a block by
\(1,\ldots,12\), listing the identity columns first and the six
columns on the other side next. A pair of
rooted trees in parentheses denotes a new root with those children.
In the following tree each number denotes a leaf.
\[
\begin{aligned}
 A&=((3,4),(8,10)),& B&=(A,(11,12)),& C&=(B,(1,6)),\\
 D'&=(C,(2,5)),& E'&=(D',9),& T_0&=(E',7).
\end{aligned}
\]
For \(m\ge3\), take any tree with \(m\) leaves and all internal
vertices of degree three, and replace each of its leaves by a copy of
\(T_0\), attaching the former leaf edge to the root of the copy.
For \(m=2\) join the two roots. For a single block
suppress the degree-two root.

We show that every edge has width at most three.
Across a cut between whole blocks, the rank on a side of \(b\) blocks
is at most \(6b+1\). The side consists of \(6b\) identity columns and
\(6b\) columns of \(P_m\), each a column of \(D_0\) plus possibly
\(U\). So all its columns belong to the coordinate space
of these blocks enlarged by the one vector \(U\). Applying the bound
on both sides gives \(\lambda\le2\).

For a cut inside a block, take \(S\) to be the leaves below the cut.
A singleton or pair gives \(\lambda(S)\le2\) immediately. The other
proper subtrees are \(A,B,C,D',E'\). Each avoids label 7, the only
column changed in its block. Let \(W=[12]\) and let \(\rho\) denote
rank in the comparison block \([I_6\mid D]\). The elements of \(S\)
have the same coordinates as in the comparison block and zero
elsewhere, so \(\rk S=\rho(S)\).

Project the remaining columns onto the six coordinates of the block.
Among the columns of the block, only label 7 is changed by the
update, and it projects to its column in the comparison block plus
\(u=De_3\). The first column of every other block projects to \(u\)
alone, and all other columns project to zero. Here \(u\) is the
column with label 9, the only extra direction. So the projections
lie in the span of \((W\setminus S)\cup\{9\}\) in the comparison
block. The
\(6(m-1)\) identity columns of the other blocks lie in the kernel of
the projection. Factoring out their span, the rank of all remaining
columns is at most \(6(m-1)\) plus the rank of their projections.
Since \(\lambda(S)=\rk S-6m\) plus that rank,
\[
 \lambda(S)\le \rho(S)+\rho((W\setminus S)\cup\{9\})-6 .
\]
The two ranks are given below. They can be read off by eliminating
the unit columns in each set and reducing the remaining columns of \(D\).
\[
\begin{array}{c|ccccc}
 S&A&B&C&D'&E'\\ \hline
 \rho(S)&3&4&5&6&6\\
 \rho((W\setminus S)\cup\{9\})&5&4&3&2&2
\end{array}
\]
Thus every edge has width at most three. Every branch decomposition
on at least four leaves has an edge with at least two leaves on
each side. For this edge \(\lambda(S)\ge2\) by
Proposition~\ref{prop:conn}, so its width is at least three.
\end{proof}

Together with Section~\ref{sec:reduction} this proves Theorem~\ref{th:main}.
In particular the word still carries all the choices if the tree is
provided as part of the instance.

\subsection{Why the smaller width always works}

At width two we can fix the partners before the order is known: one
bijection serves every order at once. The resulting bijection is the
one in the definition of a \emph{strongly base orderable} matroid.
We give the short argument to make the positive side of the threshold
independent of structural characterizations of this class.

\begin{proof}[Proof of Theorem~\ref{th:two}]
We use two elementary facts about deletion and contraction. First,
passing to a deletion cannot increase branch-width. Let \(M'\) be
the deletion of an element \(e\), of rank \(r'\), and let the rank of
the original matroid be \(r\). Remove the relevant leaf and suppress
its parent. Each edge of the resulting tree gives a cut \(\{S,T\}\)
of \(M'\). In the original matroid it gives the cut \(\{S,T\cup\{e\}\}\),
and the ranks of \(S\) and \(T\) do not change under deletion.
Submodularity of the rank function, applied to \(T\cup\{e\}\) and the
ground set without \(e\), gives \(\rk(T\cup\{e\})+r'\ge r+\rk(T)\).
For any surviving cut the rank of the side that lost the element
falls by at least the drop \(r-r'\) in total rank, so \(\lambda(S)\)
does not increase.

Second, the dual matroid, whose bases are complements of bases, has
the same connectivity function. Indeed on a ground set \(W\) its rank is
\[
             \rk^*(S)=|S|+\rk(W\setminus S)-\rk(W).
\]
This follows by minimizing the number of elements of \(S\) in a
basis. A set is independent in the dual exactly when it is disjoint
from some basis, so \(\rk^*(S)\) is \(|S|\) minus the least number of
elements that a basis has in \(S\). Every basis has at least
\(\rk(W)-\rk(W\setminus S)\) elements in \(S\), and a basis extending
a basis of \(W\setminus S\) has exactly that number. Substituting the
formula into the definition of \(\lambda\) leaves it unchanged.
Thus contraction, which is dual to deletion, also preserves the width bound.

Restrict to \(W=X\cup Y\) and induct on the common size \(r\).
By the first fact the restriction still has branch-width at most two.
The assertion is immediate for \(r\le1\). Otherwise two leaves \(a,b\)
have a common neighbor, for example at one end of a longest path.
For \(S=\{a,b\}\) the cut at the third incident edge gives
\[
               \rk(S)+\rk^*(S)=2+\lambda(S)\le3 .
\]
There are no loops or coloops, since each element belongs to one of
the complementary bases and is absent from the other. Thus \(a,b\)
are parallel in the matroid or its dual, meaning that they form a
dependent pair of nonloops. Work in whichever makes them parallel.
Both \(X\) and \(Y\) are bases in either matroid. Parallel elements
cannot lie in one basis, so after relabeling
\(a\in X\) and \(b\in Y\).

Contract \(a\) and delete \(b\). The remaining sets \(X-\{a\}\) and
\(Y-\{b\}\) are bases, since the parallel elements are interchangeable.
They are complementary bases of a matroid of branch-width at most
two and rank \(r-1\). Use the inductive bijection on these sets and
pair \(a\) with \(b\).
Every basis of the smaller matroid lifts to a basis by adjoining
either one of \(a,b\). Thus exchanging any subset of the pairs leaves
two complementary bases. If the subset contains \(a\), the role of
\(a\) is taken by \(b\). The same statement holds upon returning
from the dual since complementation interchanges the two sets.
\end{proof}

\section{How many prefixes can a certificate of failure need?}\label{sec:many}

The five checkpoints of Proposition~\ref{prop:short} detect a highly
synchronized obstruction. We now construct hard instances in which
even a carefully chosen set of tests must be large. Call an order
with no completion \emph{incompletable}. An intermediate checkpoint
is \emph{essential} for an incompletable order if the order passes
the set of all other checkpoints. Thus every set of checkpoints
witnessing failure has to include it.

\begin{lemma}\label{lem:critical}
Let the formula in Section~\ref{sec:reduction} be unsatisfiable.
If deleting a particular clause makes it satisfiable, then each of
that clause's three occurrences gives a distinct essential checkpoint.
All the checkpoints obtained this way, over all such clauses, are
distinct.
\end{lemma}
\begin{proof}
Keep the original word, including the block for the clause in question.
Choose an assignment satisfying all other clauses. It exists by
assumption, and since the formula is unsatisfiable it falsifies each
of the three literals in this one. Pick any of these occurrences,
say in slot \(t\). Use the usual repairs for the assignment, choosing
a true occurrence for every other clause. For the exceptional clause
take the selected repair at \(t\).

Its marked gap starts with the final event at boundary \(t\) and ends
with the first event at \(t+1\), by the rule in
Section~\ref{sec:batches}. Hence this repair is active only at \(k(t)\).
Apart from that one prefix, the argument for a satisfying assignment
applies unchanged. At \(k(t)\) the variable block and the exceptional
clause block both require a selected repair, because the occurrence
lies in the region of a falsified literal. The selected determinant
vanishes by \eqref{eq:update}, since two of its factors \(a_i\) vanish.
The complementary determinant is nonzero. Thus the same permutation
of the partner elements passes all other tests. We impose no basis
condition at the missing prefix.

Each occurrence has its own slot, and each such slot starts with a
nonempty batch containing the corresponding clause event. Therefore
the indices \(k(t)\) are distinct and lie strictly between zero and
the rank. The full order has no completion by the reduction.
\end{proof}

For example, the word of rank 678 at the end of
Section~\ref{sec:reduction} has at least 24 essential checkpoints.
The following construction makes the number comparable to the rank
while retaining the full decision problem.

\begin{proof}[Proof of Theorem~\ref{th:many}]
Start with a formula \(\Phi\) on \(n\) variables and \(h\) clauses
with three distinct variables per clause. Fix an integer
\(s\ge\max\{4,n+h,90/\varepsilon\}\), using the least such integer.
We replace \(\Phi\) by an equivalent formula with \(s^2\) final
clauses. If \(\Phi\) is unsatisfiable, deleting any one of these
clauses restores satisfiability.

Introduce a variable \(z\) and a fresh variable \(w_j\) for each
clause \(j\). Replace clause \(\ell_1\vee\ell_2\vee\ell_3\) by
\[
       (\neg z\vee\ell_1\vee w_j),\qquad
       (\neg w_j\vee\ell_2\vee\ell_3).
\]
For \(z\) true these two clauses admit a choice of \(w_j\) exactly
when the original clause holds. For \(z\) false we can always set
\(w_j\) false.

Introduce two disjoint lists of new variables
\(p_1,\ldots,p_s\) and \(q_1,\ldots,q_s\). Require at least one true
variable in each list. For the first list the following \(s-2\) clauses use \(s-3\)
fresh variables \(a_i\).
\[
\begin{aligned}
 &p_1\vee p_2\vee a_1,\\
 &\neg a_i\vee p_{i+2}\vee a_{i+1} &&(1\le i\le s-4),\\
 &\neg a_{s-3}\vee p_{s-1}\vee p_s .
\end{aligned}
\]
If all entries are false, the clauses force each \(a_i\) true and
the last clause fails. Otherwise set \(a_i\) true precisely when
the first \(i+1\) entries are all false. Then \(a_i\) true forces
\(a_{i+1}\) or \(p_{i+2}\) to be true. If \(a_{s-3}\) is true, the
first \(s-2\) entries are false, so \(p_{s-1}\) or \(p_s\) is true and
the last clause holds. Use separate auxiliary
variables for the other list. Finally add all \(s^2\) clauses
\[
        \neg p_i\vee\neg q_j\vee z \qquad (1\le i,j\le s).
\]
Some pair \(p_i,q_j\) must both be true, so \(z\) is forced true.
The new formula is satisfiable exactly when \(\Phi\) is.
Every clause still uses three distinct variables.

Suppose that \(\Phi\) is unsatisfiable, and delete one of the last
\(s^2\) clauses, say the one for the pair \(i,j\). Make just these
two entries true among the two lists,
set \(z\) and all \(w_j\) false and fill in the auxiliary variables as
above. This satisfies the reduced formula. Lemma~\ref{lem:critical}
now gives three essential checkpoints for the deleted clause in the
one word built from the full new formula, and the checkpoints for
different clauses are distinct. The word has at least \(3s^2\) essential
checkpoints.

There are \(n'=n+h+4s-5\) variables and \(h'=2h+2(s-2)+s^2\) clauses.
The rank is \(r=6m\), where
\[
      m=35n'+h'=s^2+142s+35n+37h-179\le s^2+179s .
\]
The last inequality uses \(n+h\le s\). It follows that
\[
         \frac{3s^2}{r}\ge\frac{s}{2(s+179)}
                      >\frac12-\frac{179}{2s}>\frac12-\varepsilon .
\]
The last inequality uses \(s\ge90/\varepsilon\), so the number of
essential checkpoints exceeds \((1/2-\varepsilon)r\).
For fixed \(\varepsilon\) the construction is polynomial. All positive
witnesses, including those omitting one checkpoint, use only partners
from the same block. The impossibility at all checkpoints holds even
with partners allowed from any block.
\end{proof}

\section{Reversing an arbitrary partition}\label{sec:free}

We now allow both orders to vary. Write \(L,R\) for an arbitrary
partition into two bases of \(M_m\), and call \(L\) the left side and
\(R\) the right side. A block need not contain six
elements of \(L\). The first task is to describe exactly which local
splits are compatible with the two global basis conditions.

\subsection{The basis rule}

Write the twelve columns of one comparison block as
\(T=[I_6\mid D]\), and put \(w\trans=[0\mid v\trans]\), with six
initial zeros. Then \(T+uw\trans=[I_6\mid E]\). In block order, the
full representation is a direct sum of copies of \(T\) plus the column
\(U\) times the row formed by repeating \(w\trans\). For a subset
\(S\) of the twelve labels, write \(T_S,w_S\trans\) for the
corresponding columns and entries.

For a six-element set \(S\), put
\[
 a=\det T_S,\qquad b=\det(T_S+uw_S\trans)-a .
\]
Assign it type \(\tr{0},\tr{1},\tr{F}\) for \((a,b)=(1,0),(1,1),(0,1)\),
respectively. Thus \(a\) records whether the columns of \(T_S\) are
independent, and \(a+b\) whether they are independent after the
update. Types \(\tr{0},\tr{1}\) are called \emph{regular types}.
A five-element set has type \(-\) if \([T_S\mid u]\) is invertible.
A seven-element set has type \(+\) if appending the row \(w_S\trans\)
to \(T_S\) gives an invertible matrix. All remaining sets are invalid.

\begin{lemma}\label{lem:basis}
A set of \(6m\) elements is a basis precisely when the list of its
block types has one of the following forms.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All types are regular, and the number of \(\tr{1}\)'s is even.
\item One type is \(\tr{F}\) and all others are regular.
\item There is one \(-\), one \(+\), and all other types are regular.
\end{enumerate}
In (ii) and (iii) the number of \(\tr{1}\)'s may have either parity.
\end{lemma}
\begin{proof}
The list of block types records, for each block, the type of the part
of the set lying in that block.
If every block supplies six columns, use \eqref{eq:update}. With all
\(a_i=1\) the determinant is \(1+\sum_i b_i\), which over \(\F\) is
one exactly when an even number of the \(b_i\) equal one. This is
(i). With one \(a_i=0\) only its \(b_i\) can contribute, and the
determinant is one exactly for type \(\tr{F}\). This is (ii).
With two or more zero \(a_i\)'s the determinant vanishes.

For unequal sizes, the rank before the update is at most the sum
over the blocks of the smaller of six and the number of columns
supplied. An update of rank one can raise the rank by at most one.
The sum falls short of \(6m\) by the number of elements missing from
blocks of size below six. Thus there must be one block of size five
and one of size seven,
with six everywhere else.

In the column expansion a nonzero term must replace a column of
the seven-element block, for otherwise the seven ordinary columns of
that block would have to occupy its six rows.
Only the part of \(U\) supported on the
five-element block can then contribute, filling its missing
dimension. Summing over the seven choices of the replaced column
gives the expansion along the appended row \(w_S\trans\) in the
larger block. The determinant is therefore the product of the
two augmented determinants and the ordinary determinants of all
six-element blocks. Signs disappear over \(\F\).
\end{proof}

Record the type on the left followed by the type on the right.
For instance, \(\tr{10}\) means type \(\tr{1}\) on the left and
\(\tr{0}\) on the right. The following table counts the choices of
the left subset for which both local types are defined.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Split & \(\tr{00}\)&\(\tr{10}\)&\(\tr{01}\)&\(\tr{F0}\)&\(\tr{0F}\)&\(-+\)&\(+-\)\\
\midrule
Count & 228 & 10 & 10 & 62 & 62 & 72 & 72\\
\bottomrule
\end{tabular}
\end{center}
The counts come from testing a subset and its complement for all
\(2^{12}\) subsets. Only these seven splits occur. The global list
must also pass Lemma~\ref{lem:basis} on both sides. In particular,
if a block has split \(-+\), exactly one other block has split \(+-\).

\subsection{Five patterns on twelve elements}\label{sec:local}

Track the left subset of one block as the trades proceed. An
\emph{internal exchange} removes one
of its original elements and adds one that originally belonged to
the right side, both previously unmoved. One step of a trade between
two blocks adds an element in one block and removes one in the other.
We call these local changes an \emph{addition} and a \emph{removal}.

\begin{lemma}[Finite verification]\label{lem:paths}
Each row of the table can be realized for every left subset with
the stated initial split. Each entry is
the split after the indicated number of local changes. The final left
set is the initial right set, and every element changes sides exactly
once. Interchanging the sides gives the transposed patterns.
\begin{center}
\begin{tabular}{@{}c*{8}{c}@{}}
\toprule
Pattern & Initial & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
A & \(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\\
B & \(\tr{10}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{01}\)&\\
C & \(\tr{10}\)&\(\tr{F0}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{0F}\)&\(\tr{01}\)&\\
D & \(\tr{F0}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{0F}\)&\\
E & \(-+\)&\(-+\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(\tr{00}\)&\(+-\)&\(+-\)\\
\bottomrule
\end{tabular}
\end{center}
All changes are internal exchanges except changes 2 and 6 of pattern
E, which are additions. In its transpose these two changes are removals.
\end{lemma}

\begin{proof}
Here is a finite recurrence specifying the calculation. Label the
positions \(1,\ldots,12\) in the order of \(T\). Fix a pattern and
an initial left subset \(S_0\) of its required split. Begin with the
family \(\{S_0\}\). To form the next family, for every current set
\(S\) take all
\[
        (S\setminus\{x\})\cup\{y\},\qquad
        x\in S\cap S_0,\qquad y\in [12]\setminus(S\cup S_0).
\]
For an addition use \(S\cup\{y\}\) with the same choices of \(y\).
Keep precisely those sets with the required next split. The
restrictions on \(x,y\) ensure that an element is never used twice:
\(x\) is an original left element that has not moved, and \(y\) an
original right element that has not moved.

For patterns A through E the numbers of starting subsets for which
the final family contains \([12]\setminus S_0\) are, respectively,
\[
                    228,\qquad 10,\qquad 10,\qquad 62,\qquad 72 .
\]
These exhaust the required starts, including both patterns for every
split \(\tr{10}\). Their sum is \(382\). The file \texttt{routes.csv} gives a path for
each of the 382 tests. The independent verifier described in
Section~\ref{sec:checks} checks the path and the coverage of the table.
Exchanging the left and right sets throughout a path proves the
statement for its transpose.
\end{proof}

\subsection{Putting the local paths together}

\begin{proof}[Proof of Theorem~\ref{th:free}]
The proof has three phases. In the opening, every block makes its
first two local changes. In every pattern the split after two changes is \(\tr{00}\). The
same is true two changes before the end. We schedule the opening so
that both global sets remain bases.
Then we can run the middle parts freely. The last two changes will
use the symmetry of the table.

\paragraph{Blocks of split \(\tr{00}\).}
Use pattern A. The first two changes leave the types unchanged.
Perform them in any order that respects the chosen local paths.

\paragraph{Blocks of split \(\tr{10}\).}
If the left side has an \(\tr{F}\) or a pair \(-,+\) elsewhere,
the parity of its regular types is unrestricted. Use pattern B
in each \(\tr{10}\) block and perform the first two changes of each.
The exceptional blocks remain in place and all right types in
these moving blocks stay \(\tr{0}\).

Otherwise the number of \(\tr{10}\) blocks is even. Pair them up.
For each pair use pattern C in the first block and B in the second.
Do their first two changes alternately, starting with C. The two
splits run through
\[
 (\tr{10},\tr{10})\ \longrightarrow\
 (\tr{F0},\tr{10})\ \longrightarrow\
 (\tr{F0},\tr{00})\ \longrightarrow\
 (\tr{00},\tr{00})\ \longrightarrow\
 (\tr{00},\tr{00}).
\]
While the left parity changes, the first block supplies the sole
\(\tr{F}\). When that type disappears the number of \(\tr{1}\)'s
has dropped by two. The right side is unaffected. Treat all
\(\tr{01}\) blocks by the same procedure with the sides interchanged.

\paragraph{The remaining blocks.}
Every regular type now present is \(\tr{0}\). Use D or its transpose
for each \(\tr{F0}\) or \(\tr{0F}\) block. Its first change removes
the exceptional type on one side and leaves even parity there.
Its second change preserves \(\tr{00}\).

If there is an unequal pair of blocks, that is, a block of size five
and one of size seven, they have splits \(-+\) and
\(+-\), with no \(\tr{F}\) on either side. Use E and its transpose.
Perform the first internal exchange of each, preserving both splits.
Combine the addition of the second change in the first block and
the removal in the second block into one symmetric exchange. This
turns both splits into \(\tr{00}\).

\paragraph{The middle and the end.}
Run each local path until just two changes remain. Every intervening
change is internal and preserves \(\tr{00}\). Now take the list of
block indices used in the opening, treating the simultaneous change
in two blocks as a single event. Read that list backwards. Each time
a block is called, perform its next unused change along the chosen
path. In particular, the two sixth changes of the unequal pair occur
together.

To verify the closing steps, let a local path have length \(d\), so
that its positions run from \(0\) to \(d\).
For \(j=0,1,2\), the split at position \(d-j\) is the transpose of
the split at position \(j\). Thus after each closing event the whole
list of splits is obtained by interchanging the sides at the
corresponding opening state. Both basis tests hold by
Lemma~\ref{lem:basis}. The actual elements used in the closing steps
are fresh by Lemma~\ref{lem:paths}.

Each element has now moved exactly once, giving \(6m\) exchanges.
All are internal unless the unequal pair is present. In that case
there are exactly two trades between blocks. In a block whose left
side grows from five to seven elements, an internal trade preserves
its size and any other trade changes it by at most one. Thus two
are necessary.
\end{proof}

With the local paths stored once, the construction takes a linear
number of operations in \(m\) on block indices and twelve-bit masks.
The input here is the partition in the given block labeling.

\section{Finite calculations}\label{sec:checks}

Several steps above rest on finite calculations over \(\F\). They are
short programs in exact arithmetic, and we now say what each checks.

The six-row tables in Section~\ref{sec:family} use the two minor
tests in \eqref{eq:two}. The program \texttt{binary.py} computes
them for every equal-sized pair of row and column sets. It also
checks the omission calculation of Proposition~\ref{prop:short}.
The comparison with formulas in \texttt{sat.py} is a separate test
of the construction. Of the 256 subfamilies of the eight clauses on
three variables, 255 admit a completion, as predicted. The reduction
itself proves the equivalence for arbitrary formulas.

The script \texttt{strengthening.py} checks the five local rank pairs
in Proposition~\ref{prop:width} by enumerating subset sums, and tests
cuts in the full representations for \(1\le m\le8\). It also checks
all 24 single omissions for the rank-678 example by computing both
ranks at every step and tests the two-list construction for
\(s=4,5,9\) by counting the active repairs at every prefix.

The program \texttt{check\_examples.py} returns to the small
examples. It rechecks the four-vertex example in
Section~\ref{sec:opening}, the two row lists in the proof of
Proposition~\ref{prop:conn}, the event order of
Section~\ref{sec:batches} on 260 formulas, and the two-block example
below. The program \texttt{examples.py} writes the instances of
ranks \(66\), \(672\) and \(678\) to \texttt{examples.json} and
verifies their supplied orders by direct elimination.

The computer-assisted part of Theorem~\ref{th:free} is confined to
the split counts and Lemma~\ref{lem:paths}. The script
\texttt{make\_routes.py} generates the witnesses by elimination
and the recurrence in that lemma. Each record of \texttt{routes.csv}
lists the successive left subsets as hexadecimal masks, with the
lowest bit denoting the first identity column. For instance, a path
for pattern A is
\[
 \mathtt{03f},\quad\mathtt{06f},\quad\mathtt{0e7},\quad
 \mathtt{1c7},\quad\mathtt{3c3},\quad\mathtt{7c2},\quad\mathtt{fc0}.
\]
Its first change trades the fifth identity column for the first
column on the other side of the block.

For a concrete instance of the two exchanges between blocks, take
the initial left masks \(\mathtt{01f}\) and \(\mathtt{fe0}\) in two
blocks. The first block uses this path of pattern E,
\[
 \mathtt{01f},\quad\mathtt{097},\quad\mathtt{0b7},\quad
 \mathtt{0e7},\quad\mathtt{1e5},\quad\mathtt{3e1},\quad
 \mathtt{7e1},\quad\mathtt{fe0}.
\]
The other block uses the complementary masks. At the second local
change the first block gains label \(6\) and the second block gives
up its own label \(6\). At the sixth change the corresponding label
is \(11\). These are the two simultaneous changes in the proof. The
other ten exchanges are internal.

The script \texttt{check\_routes.py} reads the witnesses without
running the search and shares no code with it.
It tests a binary square matrix of size \(d\)
by checking that the columns have \(2^d\) distinct subset sums.
It classifies all 4,096 left subsets and checks both local types
after every change, the changed labels, the final complement and
the coverage of every required initial subset. The program
\texttt{free\_orders.py} implements the construction on arbitrary
input partitions. All files and the commands to reproduce the
calculations are included with the manuscript.

\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{abbrv}
\bibliography{references}

@article{Gabow,
  author={Harold Gabow},
  title={Decomposing symmetric exchanges in matroid bases},
  journal={Mathematical Programming},
  year={1976},
  volume={10},
  pages={271--276},
  doi={10.1007/BF01580672},
  note={\href{https://doi.org/10.1007/BF01580672}{doi:10.1007/BF01580672}}
}

@article{BMS,
  author={Krist{\'o}f B{\'e}rczi and Bence M{\'a}trav{\"o}lgyi and Tam{\'a}s Schwarcz},
  title={Reconfiguration of basis pairs in regular matroids},
  journal={Journal of Combinatorial Theory, Series B},
  volume={177},
  year={2026},
  pages={105--142},
  doi={10.1016/j.jctb.2025.10.009},
  note={\href{https://doi.org/10.1016/j.jctb.2025.10.009}{doi:10.1016/j.jctb.2025.10.009}}
}

@article{KRZ,
  author={Dani Kotlar and Elad Roda and Ran Ziv},
  title={On sequential basis exchange in matroids},
  journal={SIAM Journal on Discrete Mathematics},
  volume={35},
  number={4},
  pages={2517--2519},
  year={2021},
  doi={10.1137/19M1291261},
  note={\href{https://doi.org/10.1137/19M1291261}{doi:10.1137/19M1291261}}
}

@misc{Docker,
  author={Janosch D{\"o}cker},
  title={Monotone {3-Sat-$(2,2)$} is {NP}-complete},
  howpublished={\href{https://arxiv.org/abs/1912.08032}{arXiv:1912.08032}},
  year={2019}
}

@article{HOSW,
  author={Rhiannon Hall and James Oxley and Charles Semple and Geoff Whittle},
  title={On matroids of branch-width three},
  journal={Journal of Combinatorial Theory, Series B},
  volume={86},number={1},pages={148--171},year={2002},
  doi={10.1006/jctb.2002.2120},
  note={\href{https://doi.org/10.1006/jctb.2002.2120}{doi:10.1006/jctb.2002.2120}}
}

@misc{Mira,
  author={{Mira}},
  title={Prescribing the Last Exchange at Branch-Width Three},
  howpublished={\href{https://github.com/Mira-Cult/math/blob/85b63806bb4c38a7615f8bb7b33cc95835236d92/notes/combinatorics/serial-symmetric-exchange/paper/paper.pdf}{Repository manuscript, 12 December, revision \texttt{85b6380}}},
  year={2026}
}
\end{document}